\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Degrees of extensions with rational points}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Degrees of Extensions with Rational Points and the Brauer-Manin Obstruction},
  pdfkeywords={Rational points, number fields, degree spectra, Brauer-Manin obstruction, zero sums}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{dashedarrowright}{21E2}
  \pdfglyphtounicode{notlessequal}{2270}
  \pdfglyphtounicode{subsetnoteql}{228A}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txmia/M}{1D510}
  \pdfglyphtounicode{tfm:txsy/L}{2112}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}

\newcommand{\ol}{\overline}

\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Res}{Res}

\newcommand{\hd}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\N}{\mathbb N}
\newcommand{\BM}{\mathrm{BM}}
\newcommand{\PP}{\mathbb P}

\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\SB}{SB}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\begin{document}
\title{Degrees of Extensions with Rational Points\\and the Brauer--Manin Obstruction}

\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Over a number field \(k\), which sets of degrees occur among finite extensions admitting a point of a fixed scheme? We show that requiring solubility over every extension of each allowed degree gives the same classification, provided one may change the scheme. For finite-type schemes the sets are exactly the eventually periodic sets closed under taking positive multiples. For smooth projective geometrically rationally connected varieties on which the Brauer--Manin obstruction suffices after every finite extension, they are the nonempty sets closed under addition. In this second class the least order of the Brauer group modulo constants for solubility over exactly the fields of degree at least \(b\) is \(2b-1\).
Given a nonempty subset \(S\) of a finite abelian group, we construct a geometrically unirational variety whose joint Brauer evaluation image at one place is the \(h\)-fold sumset \(hS\) over every local extension of degree \(h\). We compute its Brauer group, the adelic closure of its rational points and the degrees of its zero-cycles after finite extension.
\end{abstract}



\section{Which degrees can occur?}

A variety may have a point over one quadratic field and none over another. Can we replace the variety by a scheme with the same set of degrees, but with a point over \emph{every} extension of each degree on the list? Consider, for example, the two sets
\[
       \{2,3,4,5,\ldots\},\qquad 2\N\cup3\N ,
       \quad\text{where }\N=\{1,2,3,\ldots\}.
\]
Both occur for smooth projective schemes. The missing degree \(2+3=5\) in the second set matters if one asks for a single rationally connected variety whose failures of the Hasse principle are all explained by the Brauer group.

Fix a number field \(k\). For a finite-type \(k\)-scheme \(Y\) write
\[
 D(Y)=\{[L:k]:L/k\text{ finite},\ Y(L)\ne\varnothing\}.
\]
We say that \(Y\) realizes \(D\) \emph{uniformly in the degree} if for every finite extension \(L/k\)
\begin{equation}\label{uniform}
                       Y(L)\ne\varnothing\ \Longleftrightarrow\ [L:k]\in D .
\end{equation}
The ordinary spectrum \(D(Y)\) requires just one witness for each degree in it. Condition \eqref{uniform} specifies the answer field by field. For instance, the spectrum of \(\operatorname{Spec} E\) for a quadratic extension \(E/k\) is \(2\N\), but among quadratic fields only \(E\) itself gives a point, up to \(k\)-isomorphism.

For smooth projective geometrically integral \(Y\), let \(Y(\A_L)^{\Br}\) be the set of adelic points over \(L\) orthogonal to \(\Br(Y_L)\) under the sum of local invariants. We use the full adelic topology, including at infinity. We consider the property
\begin{equation}\label{hp}
  Y(\A_L)^{\Br}\ne\varnothing\ \Longrightarrow\ Y(L)\ne\varnothing
              \qquad\text{for every finite }L/k .
\end{equation}

\begin{theorem}\label{main}
For a subset \(D\subseteq\N\), the following are equivalent.
\begin{enumerate}
\item \(D\) is nonempty and closed under addition.
\item \(D=D(Y)\) for a smooth projective geometrically rationally connected variety satisfying \eqref{hp}.
\item A smooth projective geometrically integral, geometrically unirational variety \(X\) realizes \(D\) uniformly in the degree and satisfies
\[
                  \ol{X(L)}=X(\A_L)^{\Br}
                  \qquad\text{for every finite }L/k.
\]
\end{enumerate}
In (iii) one can require points everywhere locally, a cyclic geometric Brauer group, and Zariski density over every finite extension giving a point.
\end{theorem}

\begin{theorem}\label{all}
For arbitrary finite-type schemes, the possible sets \(D(Y)\) are exactly the eventually periodic subsets of \(\N\) closed under taking positive multiples. Each is realized uniformly in the degree by a smooth projective scheme and by a smooth affine scheme. These may be taken to be finite disjoint unions of geometrically integral, geometrically unirational varieties.
\end{theorem}

Eventual periodicity means that there is a fixed \(t>0\) such that \(d\in D\) if and only if \(d+t\in D\) for all sufficiently large \(d\). We allow the empty scheme. Corollary~\ref{pieces} describes the number of components needed in the class of Theorem~\ref{main}.

Write \(\Br_0\) for the image of the constants in the cohomological Brauer group and \(\Br_1\) for the kernel of restriction to an algebraic closure.

\begin{theorem}\label{optimal}
For \(b\in\N\), among smooth projective geometrically rationally connected varieties satisfying \eqref{hp} and realizing \(\{d:d\ge b\}\) uniformly in the degree, the minimum of \(|\Br(X)/\Br_0(X)|\) is \(2b-1\). The minimum is attained with a cyclic group mapping isomorphically onto the geometric Brauer group.
\end{theorem}

\subsection{A local construction independent of splitting type}

Write \(G=\bigoplus_{i=1}^r\Z/n_i\Z\), with \(n_i\ge2\), and identify the \(i\)-th factor with \(\frac1{n_i}\Z/\Z\) by \(a\mapsto a/n_i\). For a nonempty subset \(S\subseteq G\) put
\[
 hS=\{s_1+\cdots+s_h:s_i\in S\}.
\]
Repetitions are allowed. For classes \(\beta_i\in\Br(X)[n_i]\) and a finite extension \(M/k_v\), write \(e_M(x)=(\inv_M\beta_i(x))_i\).

\begin{theorem}[Local sumsets]\label{sumsets}
Given \(G,S\) as above, choose any finite place \(p\) of sufficiently large residue characteristic in terms of \(G,S\). There is a smooth geometrically integral affine variety \(V/k\) with a smooth projective compactification \(X\), geometrically unirational, and classes \(\beta_i\) as above, such that the following hold.
\begin{enumerate}
\item For every field extension \(K/k\), sending each coordinate generator to the class of \(\beta_i\) and then restricting gives isomorphisms
\[
 \bigoplus_i\Z/n_i\Z \ \xrightarrow{\ \sim\ }\ \Br(X_K)/\Br_0(X_K)
             \ \xrightarrow{\ \sim\ }\ \Br(X_{\ol K}).
\]
\item For every place \(v\) and finite extension \(M/k_v\) of degree \(h\),
\begin{equation}\label{local}
      e_M(V(M))=e_M(X(M))=
      \begin{cases}
       hS& v=p,\\
       \{0\}& v\ne p.
      \end{cases}
\end{equation}
\item For every finite \(L/k\), put \(e=\sum_w e_{L_w}\) on \(X(\A_L)\). Then
\begin{equation}\label{closure}
      e(X(\A_L))=[L:k]S,\qquad
      \ol{V(L)}=\ol{X(L)}=X(\A_L)^{\Br}=e^{-1}(0).
\end{equation}
If \(X(L)\ne\varnothing\), then \(V(L)\) is Zariski dense in \(X_L\).
\end{enumerate}
\end{theorem}

In particular \(X(L)\ne\varnothing\) exactly when \(0\in [L:k]S\). For \(S\) consisting of a generator of a cyclic group of order \(n\), this gives exactly the multiples of \(n\). If \(p\) has local degrees \(2,3\) in a quintic extension, the possible sums are \(2S+3S=5S\), just as they are at a single place of local degree five. This independence of the decomposition of \(p\) is the reason for prescribing all the local images at once.

\hd{Two uses of the sumset}
The same finite-group problem appears on both sides of the classification. For necessity, we choose extensions split completely at a finite set of places, so the adelic sum becomes a sum of independent copies of a ground-field value. For sufficiency, we must also treat places of higher local degree. By \eqref{local}, only the sum of the local degrees matters, regardless of splitting or ramification. Section~\ref{cycles} explains how the distinction between a sumset and its generated coset records the difference between effective and arbitrary zero-cycles.

\subsection{Relation to earlier results}

The necessity in Theorem~\ref{all} uses the result of Gabber, Liu and Lorenzini \cite[Proposition~7.5]{GLL} on degrees of closed points. An earlier example already realizes \(D=2\N\) uniformly. Poonen \cite[Proposition~5.1]{Poonen} constructs a Ch\^atelet surface with points everywhere locally but no rational point. Odd-degree descent \cite[Corollaire~4]{CTC} rules out points in odd degrees. Its conic bundle has four geometric singular fibers, so the even-degree theorem of Roven and Wang \cite[Theorem~1.1]{RW} supplies points over every extension of even degree. Our realization treats composite orders and arbitrary additive sets with a common construction.

Berg, Pagano, Poonen, Stoll, Triantafillou, Viray and Vogt \cite[Theorem~7.1]{Berg} prescribe local images for elementary abelian \(2\)-groups at places arising in their construction. Liang and Liu \cite[Theorem~5.4]{LL} prescribe arbitrary nonempty subsets of the dual of a finite abelian group at several places supplied by their construction, with zero image elsewhere. They assume that the number field contains a primitive root of unity of order the exponent of the group. Theorem~\ref{sumsets} works over any number field. It uses one place, which may be fixed in advance subject to a size condition, and specifies the images over \emph{all} its finite extensions. The computation of the geometric group and the proof of adelic density in the Brauer--Manin set are additional parts of the statement.

Large geometric Brauer groups also arise in invariant theory. For instance, Kang \cite[Theorem~5.4]{Kang} constructs Bogomolov multipliers containing cyclic groups of arbitrary prime-power order. For transcendental obstructions on homogeneous spaces see Linh \cite{Linh}. Linh and Wang \cite[Theorem~1.1]{LWang} show that the unramified algebraic Brauer group controls the existence of zero-cycles of prescribed degree on homogeneous spaces of connected linear groups. Corollary~\ref{index} gives geometrically unirational varieties with points everywhere locally for which the algebraic classes do not suffice.

The necessity argument uses Liang's comparison theorem \cite[Proposition~3.1.1]{Liang}. The passage from effective local data to a single field is closely related to the proof of Liang, Liu and Zhang \cite[Theorem~5.7]{LLZ} on symmetric products. Section~\ref{necessary} gives the degree argument. The polynomial test in Section~\ref{tests} lets us prescribe local invariants in Section~\ref{construction}. Section~\ref{comp} proves the geometric and adelic assertions. Sections~\ref{classification} and~\ref{size} derive the classifications and the sharp bound.

\section{Adding degrees by prescribing completions}\label{necessary}

Throughout this section \(Y/k\) is smooth, projective and geometrically rationally connected. Put
\[
       D_{\BM}(Y)=\{[L:k]: L/k\text{ finite},\ Y(\A_L)^{\Br}\ne\varnothing\}.
\]
We first treat the degrees admitting an adelic point orthogonal to the full Brauer group, without assuming \eqref{hp}.

\begin{proposition}\label{additive}
The set \(D_{\BM}(Y)\) is nonempty and closed under addition. In particular \(D(Y)\) is closed under addition if \(Y\) satisfies \eqref{hp}.
\end{proposition}

\begin{proof}
Any closed point gives a degree in the set. By \cite[Propositions~1.4.2 and 3.1.1]{Liang} the group \(B=\Br(Y)/\Br_0(Y)\) is finite, and there exists a finite Galois extension \(K/k\) such that
\[
               B\longrightarrow \Br(Y_L)/\Br_0(Y_L)
\]
is an isomorphism for every finite \(L/k\) linearly disjoint from \(K\). Here rational connectedness gives torsion-free geometric N\'eron--Severi group and vanishing of the first two coherent cohomology groups of the structure sheaf.

Choose representatives of \(B\). There is a finite set \(T\) containing the archimedean places such that outside \(T\) the representatives extend on a proper model and \(Y(k_v)\ne\varnothing\). To obtain a single such \(T\), spread out a smooth projective model with geometrically integral fibers. Invert the orders of the representatives and spread out their lifts in the Kummer sequences, enlarging \(T\) if needed. The Lang--Weil estimate \cite{LW} and smooth lifting give local points at all sufficiently large good places. These representatives have zero evaluation outside \(T\), even over finite local extensions, by properness and vanishing of the Brauer group of the ring of integers \cite{CTS}.

Suppose \(L_1,L_2\) witness the degrees \(a,b\), respectively. Choose a field \(L/k\) of degree \(a+b\), linearly disjoint from \(K\), for which
\begin{equation}\label{concat}
 L\otimes_k k_v\simeq (L_1\otimes_k k_v)\times(L_2\otimes_k k_v)
                \qquad(v\in T).
\end{equation}
To do this choose a monic separable polynomial generating each desired local algebra, translating generators to distinguish repeated factors. Sufficiently close coefficients preserve the local algebra by Krasner's lemma \cite{Serre} at finite places and by continuity of the simple roots at infinity. At one additional finite place unramified in \(K\) impose Eisenstein conditions. Weak approximation gives a monic polynomial over \(k\) with all these properties. It stays Eisenstein at places of \(K\) above the additional place.

The local algebra isomorphism \eqref{concat} gives a bijection of the factors over each \(v\in T\), including multiplicities. Copy the components of the two orthogonal adelic tuples to these factors. The local fields are identified over \(k_v\), so the invariants of the restricted classes are unchanged. Outside \(T\) use the local points over \(k_v\). The sum for each representative is zero, and constants pair trivially by reciprocity. By disjointness this covers the full Brauer group over \(L\). Thus \(a+b\in D_{\BM}(Y)\).
\end{proof}

For \(S\ne\varnothing\) in a finite abelian group \(G\), put
\[
                     Z(G,S)=\{d\ge1:0\in dS\}.
\]
The following refinement keeps track of the size of the group.

\begin{proposition}\label{split}
Suppose that \(Y\) satisfies \eqref{hp} and realizes \(D\) uniformly in the degree. Then \(D=Z(B^\vee,S)\) for a nonempty \(S\subseteq B^\vee=\Hom(B,\Q/\Z)\), where \(B=\Br(Y)/\Br_0(Y)\).
\end{proposition}
\begin{proof}
Fix a degree in \(D\), which exists by taking a closed point. For each \(v\), the polynomial argument of Proposition~\ref{additive} gives an extension of this degree split completely at \(v\). By uniformity it has a point, so \(Y(k_v)\ne\varnothing\). Let \(S\) be the image of \(Y(\A_k)\) in \(B^\vee\) under the Brauer pairing. This is well defined because global sums vanish on constants, even though individual local evaluations need not descend to \(B\).

For each \(d\ge1\) take a degree-\(d\) field linearly disjoint from \(K\) and split completely at every place of \(T\), with \(K,T\) as in the proof of Proposition~\ref{additive}. Its possible global sums on the restricted representatives are exactly \(dS\). Indeed one can group the \(d\) copies of each marked place into \(d\) independent adelic choices over \(k\), and all unmarked places contribute zero. The full obstruction disappears precisely for \(0\in dS\). Apply \eqref{hp} and uniformity.
\end{proof}

\section{Detecting integrality in nonsplit algebras}\label{tests}

We give the local tools for Theorem~\ref{sumsets}. We use the invariant theorem for local and global Brauer groups, equality of period and index over number fields and nonarchimedean local fields, and the embedding criterion for maximal subfields \cite{GS,Reiner}. In particular, restriction to a local extension of degree \(h\) multiplies the invariant by \(h\).

\subsection{A characteristic polynomial with one parameter}

For a central simple algebra \(A/F\) of degree \(n\ge2\) put
\[
 f_t(Z)=Z^n-tZ^{n-1}-1,\qquad T_A=R_A-R_A ,
\]
where \(R_A\) consists of those \(t\in F\) for which \(f_t\) is separable and occurs as the reduced characteristic polynomial of an element of \(A\).
For each condition \(x\in T_A\) we introduce a free scalar \(t\) and two elements of \(A\) with polynomials \(f_t,f_{t-x}\), both of nonzero discriminant. Reduced traces of norm-one elements give integrality tests in prime degree \cite[Proposition~2.9]{Dittmann}. In \(M_2(D)\) for a local division algebra of degree \(s>1\), the diagonal matrix with entries \(\pi^a,\pi^{-a}\) has reduced norm one but trace \(s(\pi^a+\pi^{-a})\), of negative valuation for \(a>v(s)\). Here \(\pi\) is a uniformizer of the centre, a finite extension of \(\Q_p\), and \(v\) is normalized. We therefore prescribe the entire polynomial. For a different problem concerning diophantine definitions of nonsplitting over a fixed global field see \cite{Hu}.

\begin{lemma}\label{pencil}
If \(F\) is infinite and \(A\) splits, \(T_A=F\). If \(F=\mathbb R\) and \(A\) does not split, \(R_A\) is empty. Over any complete discretely valued field of characteristic zero with \(A\) nonsplit one has \(T_A\subseteq\OO_F\). For finite residue field of sufficiently large characteristic depending only on \(n\), this inclusion is equality.
\end{lemma}
\begin{proof}
In the split case use companion matrices and avoid the finitely many bad values of \(t\) for the two discriminants. The rational function \(z-z^{1-n}\) is separable in every characteristic, so the generic discriminant does not vanish. A simple root in \(F\) of a reduced characteristic polynomial gives an idempotent of reduced rank one by the relatively prime factor decomposition. Its right ideal has dimension \(n\), forcing \(A\) to split. Over \(\mathbb R\), \(f_t(0)=-1\) and \(f_t\) has a positive root, necessarily simple when the discriminant is nonzero. At a discrete valuation with \(v(t)<0\), the polynomial \(t^{-n}f_t(tU)\) reduces to \(U^{n-1}(U-1)\). Hensel lifting gives a simple root. These observations prove all but the last assertion, with no finiteness assumption on the residue field in the integrality argument.

\hd{Simultaneous irreducibility} Over \(\F_Q\) of sufficiently large characteristic, for every \(c\in\F_Q\) some \(t\in\F_Q\) makes both \(f_t\) and \(f_{t-c}\) irreducible. The cover
\[
                z\longmapsto z-z^{1-n}
\]
has geometric monodromy \(S_n\). Indeed, take characteristic larger than \(2n!\). The cover is transitive, and for \(n>2\) the poles give an \((n-1)\)-cycle fixing one letter, hence double transitivity. The \(n\) roots of \(z^n=1-n\) are simple critical points with distinct critical values \(nz/(n-1)\). Inertia gives a transposition, so the group is \(S_n\), also for \(n=2\).

For \(c\ne0\), the two finite branch sets differ. Translation by \(c\) has orbits of length \(\operatorname{char}\F_Q>n\). At a finite branch point of just the first cover the geometric group of the compositum contains \((\tau,1)\) for a transposition \(\tau\). Its projections are surjective. Conjugation gives \(S_n\times 1\), and hence the whole product \(S_n\times S_n\). The arithmetic group is the same since it acts on the two labelled sets of roots.

It remains to justify a single bound for all shifts. Use the smooth projective curve of the Galois closure of the pair, or of one cover if \(c=0\). Write \(m\le(n!)^2\) for its degree over the line and \(g\) for its genus. The cover is geometrically connected since the arithmetic and geometric groups coincide. It is tame and has at most \(2n+1\) branch points including infinity. Thus
\[
                      2g\le 2+(2n-1)m
\]
by Riemann--Hurwitz. In the twisting proof of finite-field Chebotarev \cite{Meagher}, use an element acting by an \(n\)-cycle in each projection. A rational point of the twist over a finite unbranched parameter gives the required Frobenius cycle types. The twist has the same genus, so by the Weil bound it has at least \(Q+1-2g\sqrt Q\) points. At most \((2n+1)m\) lie over the branch points or infinity. For example, it suffices that
\begin{equation}\label{fieldbound}
            \operatorname{char}\F_Q>2n!,\qquad
            \sqrt Q>2+4n(n!)^2 .
\end{equation}
Indeed the second inequality implies \(\sqrt Q>2g+(2n+1)m\). The bound is uniform in the shift and preserved under residue field extension.

Now lift a parameter for \(c=\bar x\), with \(x\in\OO_F\). Each polynomial defines an unramified extension of degree \(n\), which splits \(A\) and embeds as a maximal subfield. This gives \(x\in T_A\).
\end{proof}

\begin{example}[Failure of the smaller characteristic bound]\label{bad}
Let \(D\) be a division algebra of degree four over \(\Q_{101}\). Although \(101>2\cdot4!\), one has
\[
   T_D=\{x\in\Z_{101}:\bar x\notin\{2,20,81,99\}\}.
\]
Indeed a separable reduced characteristic polynomial in a division algebra is irreducible, since the algebra generated by the element is a field and the reduced characteristic polynomial is a power of its minimal polynomial. Every parameter in \(R_D\) is integral. The derivative of \(\bar f_t\) is \(Z^2(4Z-3\bar t)\), and zero is never a root. Thus there can be at most one multiple root and it has multiplicity two. Any reducible reduction has at least two distinct irreducible factors, so a nontrivial coprime factorization lifts. Conversely an irreducible reduction gives an unramified maximal subfield for every lift. Writing bars for reduction, the test \(\gcd(\bar f_t,Z^{101^2}-Z)=1\) for the 101 residues gives
\[
              \bar R_D=\{\pm4,\pm5,\pm13,\pm17,\pm29,\pm32,
                      \pm35,\pm40,\pm47,\pm50\}.
\]
The test detects all reducible quartics, since each has a factor of degree one or two. Taking differences gives the four missing residues stated above.
\end{example}

\subsection{Testing a multiplication table}

A variable algebra of degree \(n\) is given by a unit and multiplication on a fixed \(n^2\)-space, with associativity and the invertibility of
\begin{equation}\label{lr}
           A\otimes A^{\rm op}\longrightarrow\End_F(A),
        \qquad a\otimes b\longmapsto (x\mapsto axb).
\end{equation}
These are the Azumaya equations over a parameter ring. Reduced characteristic polynomials are regular in these data, by descent from matrices. In characteristic zero one can also recover them recursively since the characteristic polynomial of left multiplication is their \(n\)-th power.

For a central simple algebra \(D\) of degree \(m\) choose a variable basis and let \(\delta\) be the determinant of the reduced trace pairing in that basis. Write \(\mathcal M(D)\) for the list of its structure constants, the coordinates of \(1\), and \(1/\delta\). Write \(\mathcal M_c(D)\) if the last entry is replaced by \(c/\delta\). Each occurrence uses a fresh basis, unless otherwise specified. Membership of a list in a set means membership of every entry with independent witnesses.

\begin{lemma}\label{table}
Over a complete discrete valuation ring with fraction field \(F\) of characteristic zero, integrality of \(\mathcal M(D)\) makes the corresponding order Azumaya. With finite residue field such a basis exists exactly when \(D\) is split. Over a nonarchimedean local field a basis with integral \(\mathcal M_c(D)\) always exists if \(v(c)\ge m^2\), with normalized valuation.
\end{lemma}
\begin{proof}
An integral multiplication table with integral unit defines an order. The reduced traces of its elements are integral, since the eigenvalues of left multiplication are integral and contain every reduced eigenvalue. Thus \(\delta\) is integral. In matrix units the determinant of \eqref{lr} and the trace determinant are both signs. A basis change \(P\) multiplies the first determinant by \(\det(P)^{2m^2}\), since the source changes by \(P\otimes P\) and conjugation on the target has determinant one. It multiplies \(\delta\) by \(\det(P)^2\). The determinant of \eqref{lr} for \(D\) is therefore \(\pm\delta^{m^2}\), as can be checked over a splitting field. Integrality of \(1/\delta\) makes this a unit. For a finite residue field the Brauer group of the complete valuation ring vanishes, and matrix units give the converse.

For the last assertion write \(D=M_{m/s}(D_0)\) with \(D_0\) division of degree \(s\). In the cyclic description of \(D_0\) use the unramified extension of degree \(s\), a suitable generator of its Galois group and a uniformizer as parameter \cite{Reiner}. Take an integral basis of the unramified ring multiplied by \(1,j,\ldots,j^{s-1}\), where \(j^s\) is the uniformizer. The degree-zero trace block is unimodular. Each other block pairs with the opposite power by a uniformizer times a unimodular pairing. The determinant valuation is \(s(s-1)\), and using matrix units multiplies it by \((m/s)^2\). The resulting value is at most \(m^2\).
\end{proof}

\subsection{A condition at one place}

For \(m\ge2\) and a fraction \(\lambda\in\Q/\Z\) of exact order \(m\), take constant degree-\(m\) algebras \(C,C'\) over \(k\) with invariant \(\lambda\) at \(p\), balanced by \(-\lambda\) at distinct auxiliary places, and zero elsewhere. Choose these places and \(p\) of sufficiently large residue characteristic for Lemma~\ref{pencil}. Use the condition
\begin{equation}\label{u}
                      x\in U_\lambda:=T_C+T_{C'} .
\end{equation}
It introduces a free scalar \(y\) with \(y\in T_C,\ x-y\in T_{C'}\). Over a finite extension of a completion, this tests integrality precisely above \(p\) when the local degree \(h\) satisfies \(h\lambda\ne0\). Elsewhere at least one algebra splits, the other has nonempty test set, and there is no constraint.

Here and below the description of a test concerns its solutions over local fields. We keep all variables and all equations globally. The argument producing a simultaneous global solution will be given in Section~\ref{approx}.

\section{Prescribing the image over each local extension}\label{construction}

We construct \(V\) in Theorem~\ref{sumsets}. The first equations force the evaluation vector into a coset that agrees with \(hS\) for every sufficiently large \(h\). A second set of equations singles out the smaller images in the remaining degrees. For the trivial group take \(V=\A^1\) and \(X=\PP^1\). Assume \(r>0\). Fix \(s\in S\) and put
\[
                    H=\langle S-S\rangle\subseteq G .
\]
Starting with \(0(S-s)=\{0\}\), the sets \(h(S-s)\) increase since \(0\in S-s\). Equality of two consecutive sets implies stabilization. Their union is \(H\), since the monoid generated in a finite group is a subgroup. Thus at most \(|H|-1\) strict increases are possible. Fix \(B\ge2\), for example \(B=\max(2,|H|-1)\), such that
\begin{equation}\label{stable}
                     hS=hs+H\qquad(h\ge B).
\end{equation}
Choose a prime \(\ell>B\). The degrees of all algebras used in the tests \(T\) below depend only on \(G,S,B,\ell\). For fixed \(B,\ell\) in terms of \(G,S\), take \(p\) and the auxiliary places for \eqref{u} so that \eqref{fieldbound} holds for these degrees. This is possible with a lower bound on the residue characteristic alone. Example~\ref{bad} illustrates the need for care at small residue fields. The tests have three roles.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Equations & Restriction on the local vector \(a\)\\
\midrule
\eqref{support} & \(a=0\) away from \(p\)\\
Character tests, including \eqref{coset} & \(a\in hs+H\) above \(p\)\\
Weighted tests \eqref{weight} & \(a\in hS\) above \(p\) for \(h<B\)\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Support and the coset condition}

Introduce independent variable algebras \(A_i\) of degrees \(n_i\). Write \(a\in G\) for their vector of invariants at a local point. Choose \(c\in k^\times\) with \((c)=\mathfrak p^N\) for the prime ideal of \(p\), where \(N\ge\max_i n_i^2\). Such \(N,c\) exist by finiteness of the ideal class group. Require
\begin{equation}\label{support}
                     \mathcal M_c(A_i)\ \text{in }T_{A_i}
                      \qquad (1\le i\le r).
\end{equation}
Outside \(p\) a nonsplit finite local algebra would have an integral list with \(c\) a unit, contradicting Lemma~\ref{table}. At infinity Lemma~\ref{pencil} forces splitting. Above \(p\) every vector occurs since \(v_M(c)=e(M/k_p)N\ge n_i^2\), so Lemmas~\ref{pencil} and~\ref{table} apply to each local algebra realizing the chosen invariants. Thus these conditions alone give \(\{0\}\) away from \(p\) and \(G\) above \(p\).

We next impose \(a\in hs+H\) above \(p\). For each nonzero character \(\chi:G\to\Q/\Z\) vanishing on \(H\), write
\[
  \chi(a)=\sum_i k_i a_i/n_i,\qquad 0\le k_i<n_i,\qquad
  D_\chi=\bigotimes_i A_i^{\otimes k_i},
\]
where \(a_i\) are integer representatives of the coordinates. The invariant of \(D_\chi\) is \(\chi(a)\). If \(\chi(s)=0\), require \(\mathcal M(D_\chi)\) in \(T_{D_\chi}\). This forces \(D_\chi\) to split locally. If \(\lambda=\chi(s)\ne0\), use \(C,C'\) from \eqref{u} and impose the following two tests in independent bases.
\begin{equation}\label{coset}
 \mathcal M(D_\chi\otimes C^{\rm op})\ \text{in }T_{D_\chi},
 \qquad
 \mathcal M(D_\chi\otimes C^{\rm op})\ \text{in }U_\lambda .
\end{equation}
Above \(p\) the first test in \eqref{coset} forces \(\chi(a)=h\lambda\) whenever \(\chi(a)\ne0\), and the second forces this equality whenever \(h\lambda\ne0\). Conversely equality suffices, since a split tensor product has a matrix basis. Away from \(p\) neither test restricts the bases, by \eqref{support} and \eqref{u}. Characters separate points of \(G/H\), giving precisely the desired coset.

\subsection{Recognizing large local degrees}

We need a finite list of integrality conditions that can be satisfied whenever \(h\ge B\), with no upper bound on the ramification. Write \(\pi\in k\) for a uniformizer at \(p\), \(\kappa\) for the residue field and \(M/k_p\) for a local extension with ramification index \(e\) and residue degree \(f\).

\begin{lemma}\label{localrank}
The inequality \([M:k_p]\ge B\) holds exactly when there are integral \(x_1,\ldots,x_B\in M\) such that, for every nonzero \(u\in\kappa^B\),
\begin{equation}\label{ranklist}
    t_u=\sum_j\widetilde u_j x_j\ne0,\qquad
                   \frac{1}{\pi}\left(\frac{\pi}{t_u}\right)^\ell
                   \in\OO_M .
\end{equation}
Here the tildes denote fixed integral lifts in \(k\), with zero lifted to zero.
\end{lemma}
\begin{proof}
Normalize \(v_M(\pi)=e\). The bound in \eqref{ranklist} is \(v_M(t_u)\le e-\lceil e/\ell\rceil<e\). Thus the images of the \(x_j\) are independent over \(\kappa\) in \(\OO_M/\pi\OO_M\). The latter has dimension \(ef\), as is seen by filtering by the first \(e\) powers of the maximal ideal of \(\OO_M\).

Conversely take lifts of a residue basis and multiply them by successive powers of a uniformizer of \(M\), starting at exponent zero. Take the first \(B\) elements in this order. The smallest power occurring with a nonzero coefficient determines the valuation of any \(t_u\), which is at most \(\lceil B/f\rceil-1\). For \(e\le\ell\) this is at most \(e-1\). For \(e>\ell\), \(e-\lceil e/\ell\rceil\ge\ell-1\ge B-1\). Both cases give the required bound.
\end{proof}

\subsection{Testing divisibility in small degrees}

Form a finite list of options. The first consists of the \(x_j\) and the expressions required integral in \eqref{ranklist}. For the other options we use just the pairs
\[
                            1\le b<B,\qquad u\in bS .
\]
The option indexed by \((b,u)\) must hold over \(M/k_p\) of degree \(h\) exactly when
\begin{equation}\label{scaled}
                      b\mid h,\qquad a=(h/b)u .
\end{equation}
This can be done by splitting constant algebras and comparing their classes with the variable ones.

For \(b>1\), take a constant algebra \(B_b\) of degree \(b\) with invariant \(1/b\) at \(p\), invariant \(-1/b\) at an auxiliary finite place and zero elsewhere. Start the option with \(\mathcal M(B_b)\), omitting this list for \(b=1\). By Lemma~\ref{table}, an integral list exists precisely when the invariant \(h/b\) vanishes in \(\Q/\Z\). This is the divisibility condition.

For each \(i\) choose an integer lift \(\widetilde u_i\) of the \(i\)-th coordinate of \(u\). Use a constant algebra \(C_{b,u,i}\) of degree \(bn_i\) with invariant \(\widetilde u_i/(bn_i)\) at \(p\), balanced at one other finite place and zero elsewhere. Such an algebra exists since the period divides \(bn_i\). Append the lists
\[
             \mathcal M(A_i\otimes C_{b,u,i}^{\rm op})
                       \qquad (1\le i\le r).
\]
They can all be integral precisely when \(a_i/n_i=h\widetilde u_i/(bn_i)\) in \(\Q/\Z\) for every \(i\). Once \(b\mid h\), these are exactly the remaining conditions in \eqref{scaled}, independent of the lifts. Any vector so obtained lies in \(hS\), by repeating a sum of \(b\) terms \(h/b\) times. In particular no choice of an isomorphism type of a degree-\(b\) subfield of \(M\) is required.

\subsection{One affine variety for all the choices}\label{weights}

Index the options by \(j\), with separate variables for each. Introduce scalars \(z_j\) with \(\sum_j z_j=1\), eliminating one of them. Impose
\begin{equation}\label{weight}
       z_j\in U_{1/\ell},\qquad
       z_j x\in U_{1/\ell}\quad\text{for each expression \(x\) of option \(j\)} .
\end{equation}
The nonvanishing conditions in every option apply even when its weight vanishes. Only integrality is conditional on the weight. This is harmless since the unused variables can avoid finitely many proper closed subsets over an infinite field. In particular the \(t_u\) are nonzero linear forms in the free variables.

At \(w\mid p\) with \(\ell\nmid h\), the \(z_j\) are integral and some \(z_j\) is a unit. Dividing the corresponding integral entries by this unit gives all the conditions of its option. Conversely one successful option suffices, by choosing its weight one and all other weights zero. When \(h<B\), Lemma~\ref{localrank} rules out the first option. In this range \eqref{scaled} puts every permitted vector in \(hS\), and every \(u\in hS\) occurs by taking \(b=h\). For \(h\ge B\) the first option is available and the coset condition is already exact by \eqref{stable}. This includes the case \(\ell\mid h\), where \eqref{weight} imposes no constraint. Away from \(p\) the same tests are unrestricted.

Take \(V\) to consist of the laws, bases and scalars just specified, together with the witnesses for every occurrence of \(T\) or \(U\). All inequalities are nonvanishing conditions, so the presentation is affine. The local arguments prove \eqref{local} on \(V\). In particular the use of a sum of weights has allowed different choices at different places without taking a disjoint union of varieties.

\section{Geometry and approximation}\label{comp}

We check that compactification adds no local values, lift the zero sums to global points, and compute the entire Brauer group. The lifting argument only needs the extension of the chosen classes.

\subsection{Smoothness and extension across the boundary}

\begin{lemma}\label{smooth}
The scheme \(V\) is smooth, geometrically integral and geometrically unirational. On any smooth projective compactification \(X\) the classes \(\beta_i=[A_i]\) extend to \(\Br(X)[n_i]\), and the evaluation images are as in \eqref{local}.
\end{lemma}
\begin{proof}
First take the product of the schemes of algebra laws. After passing to an algebraic closure, each is the homogeneous space \(\GL_{n_i^2}/\PGL_{n_i}\). Indeed the scheme of trivializations of the universal law is the space of choices of a vector space isomorphism with the matrix algebra, and trivializations exist \'etale locally. The law scheme is therefore smooth and geometrically integral.

Adjoin all basis changes and free scalars, including the summands for \eqref{u} and the free \(t\)'s for the differences \(T_A\). Keep the open conditions, including all discriminants. Call this parameter space \(W\). In particular each occurrence of \(T\) has its own \(t\), including the two occurrences in each \(U\), regardless of the weights. It is a nonempty open in a product of the law schemes with affine spaces and general linear groups. Nonemptiness also follows from the local construction. The map \(V\to W\) now only asks for elements with given separable reduced characteristic polynomials in given algebras. After \'etale splitting of the algebras and the polynomials each such family is the conjugacy orbit of a diagonal matrix with distinct entries, with diagonal torus stabilizer. The eigenprojectors give the inverse description in terms of ordered independent lines. Thus the morphism is smooth and surjective with geometrically integral fibers. This proves smoothness and geometric integrality of \(V\).

Over algebraically closed constants, pull back to the space of trivializations of all \(A_i\). The new parameter space is rational and all algebras split. Each matrix with the given polynomial is conjugate to its companion matrix. The matrices for which the first coordinate vector is cyclic are parametrized by the possible cyclic bases starting with this vector, an open in an affine space. Thus the pullback is rational, proving geometric unirationality.

Take a smooth projective compactification by resolution in characteristic zero \cite{Hir}. Complete the function field at any boundary divisor. If \(A_i\) is nonsplit, all entries of \eqref{support} are integral by Lemma~\ref{pencil}, even with infinite residue field. The constant \(c\) is a unit. Lemma~\ref{table} gives an Azumaya order, so the residue vanishes. The residue is also zero if the algebra splits over the completion. Completion preserves the residue field and has ramification index one, hence this computes the residue at the original divisor. Purity and generic injectivity \cite{CTS} give the claimed extensions, of order dividing \(n_i\). For any completion and any finite extension \(M\) of it, \(V(M)\) is dense in \(X(M)\) by smoothness and the local implicit function theorem. Brauer evaluation is locally constant, so the boundary contributes no new values.
\end{proof}

\subsection{Approximating a tuple with zero sum}\label{approx}

We record the matrix argument needed when a specialized polynomial is reducible.

\begin{lemma}\label{etale}
Let \(A/F\) be central simple of degree \(n\) over a field of characteristic zero. A separable monic polynomial \(f\) of degree \(n\) is a reduced characteristic polynomial in \(A\) if and only if every field factor of \(E=F[Z]/f\) splits \(A\). Any two elements with that polynomial are conjugate by \(A^\times\).
\end{lemma}
\begin{proof}
A root over a field factor gives a simple eigenvalue and hence splitting. Conversely write \(A=\End_D(D^m)\) with \(D\) division of degree \(s\), \(ms=n\). For each field factor \(E_j\), the split algebra \(E_j\otimes_F D^{\rm op}\) has a simple module of dimension \(s\) over \(E_j\). As a right \(D\)-space it has dimension \([E_j:F]/s\). Their direct sum is \(D^m\), and the generator acts with reduced characteristic polynomial \(f\) since its minimal polynomial is already \(f\). In any realization each factor must occur and these minimum dimensions exhaust \(m\). Uniqueness of the simple modules gives conjugacy.
\end{proof}

\begin{proposition}\label{lift}
For every finite extension \(L/k\), formula \eqref{closure} and the density assertion of Theorem~\ref{sumsets} hold.
\end{proposition}
\begin{proof}
By \eqref{local}, the adelic image is the sum of the sets \([L_w:k_p]S\) for \(w\mid p\). This is \([L:k]S\). By reciprocity and continuity,
\[
     \ol{V(L)}\subseteq\ol{X(L)}\subseteq X(\A_L)^{\Br}\subseteq e^{-1}(0).
\]
Take a tuple in \(e^{-1}(0)\) and prescribe neighborhoods at finitely many places of \(L\). Enlarge this finite set \(T\) to include all archimedean places, all places over \(p\) and all ramification of the constant algebras. Use Lemma~\ref{smooth} to move the points at \(T\) into \(V\) while retaining the same evaluations. We now approximate all their coordinates in three steps.

\hd{Choosing the accuracy}
Choose open neighborhoods of the new points inside \(V(L_w)\) respecting the original requirements and preserving the evaluations. Smoothness of \(V\to W\) makes their images open in \(W(L_w)\). It suffices to choose global parameters in these images and then approximate suitable local lifts in the resulting fixed fiber.

\hd{Algebras and parameters}
For each \(i\) the invariants at \(T\) sum to zero and have denominators dividing \(n_i\). The global invariant theorem and period--index equality give a degree-\(n_i\) algebra over \(L\) with those local classes, split elsewhere. Identify it locally with the prescribed law at each \(w\in T\), using equality of degrees as well as classes. Transport the coordinate bases back to this fixed algebra. Approximating these bases by a global basis gives a global law close to all the local ones. Approximate the remaining parameters of \(W\) independently in their affine coordinates, with one weight eliminated as in Section~\ref{weights}. This gives a point of \(W(L)\) in the required local images. Choose lifts of this point in the prescribed local neighborhoods.

\hd{The polynomial fibers}
For each polynomial, every field factor of its global \'etale algebra splits the corresponding central simple algebra. At places over \(T\) this follows from the preceding local realizations and Lemma~\ref{etale}. Outside \(T\) all the algebras in the polynomial equations are split. Apply the local-global theorem for the Brauer group over each field factor, then Lemma~\ref{etale} over \(L\). A global element so obtained can be conjugated to the chosen local elements at the places of \(T\). Approximate the conjugating elements by one global invertible element, using that the invertible locus is open in a vector space. Doing this independently for each polynomial gives the required point of \(V(L)\).

Finally, if there is a rational point, vary one component of its diagonal adele at a finite place away from \(p\). All evaluations there are zero. Smooth local points are Zariski dense, so we can require this component to avoid any specified proper closed subset of \(X_L\). The approximation just proved yields Zariski density.
\end{proof}

\subsection{The Brauer group after arbitrary extension of constants}

We give the computation because a prescribed list of evaluations alone would not determine the geometric Brauer group.

\begin{lemma}\label{orbit}
Let \(A/F\) be central simple of degree \(n\ge2\), and let \(f\) be a monic separable irreducible polynomial of degree \(n\), in characteristic zero. The variety of elements with reduced characteristic polynomial \(f\) has a smooth projective model
\[
             P_f=\Res_{E/F}\SB(A_E),\qquad E=F[Z]/f .
\]
For any finite product \(P\) of such models over \(F\), the map \(\Br(F)\to\Br(P)\) is an isomorphism.
\end{lemma}
\begin{proof}
We use the Severi--Brauer variety of right ideals of reduced dimension one. Over a separable closure the \(n\) factors are projective spaces of lines, indexed by the roots. Sending a matrix to its eigenlines identifies the orbit with the open where the lines span. This construction is equivariant for conjugation and for permutation of roots, so descends over \(F\).

The geometric Brauer group of \(P\) vanishes by rationality. Its geometric Picard group is a permutation lattice on the hyperplane classes. As \(f\) is irreducible, each block contributes one invariant generator, the sum of its hyperplane classes. The divisor of dependent lines descends, since its determinant equation is preserved up to scalar by changes of basis and permutations. It therefore defines a line bundle over \(F\). Its multidegree is \((1,\ldots,1)\). Thus every invariant class descends. The first Galois cohomology of the permutation lattice vanishes by Shapiro's lemma. These arguments only require transitivity within each block, even if different polynomials share a splitting field. With \(\Gamma=\Gal(\ol F/F)\), the exact sequence \cite{CTS}
\[
 \Pic(P)\longrightarrow\Pic(\ol P)^\Gamma\longrightarrow\Br(F)
 \longrightarrow\Br(P)\longrightarrow H^1(F,\Pic(\ol P))
\]
now gives the isomorphism. Here \(\ol P=P_{\ol F}\).
\end{proof}

\begin{proposition}\label{full}
The two maps in Theorem~\ref{sumsets}(i) are isomorphisms.
\end{proposition}
\begin{proof}
For \(r=0\) this follows from \(\Br(\PP^1_K)=\Br(K)\). Otherwise fix any extension \(K/k\) and put \(F=K(W)\). Each polynomial above the generic point of \(W_K\) is irreducible. Its parameter is a fresh \(t\) or \(t-x\) with \(x\) independent of that \(t\). Either is a rational coordinate over the other parameters. Irreducibility follows from the degree \(n\) of \(z\mapsto z-z^{1-n}\). The generic fiber therefore has the product model \(P\) of Lemma~\ref{orbit}, with \(F(P)=K(X)\). Any class on \(X_K\) is unramified at the prime divisors of \(P\) by properness. Purity on \(P\) and the lemma give a unique representative \(\eta\in\Br(F)\).

\hd{Independence}
The map \(\Br(F)\to\Br(K(X))\) is injective by the lemma and regularity of \(P\). Over algebraically closed constants the generic laws have independent classes of orders \(n_i\). Indeed, for any constants \(K\), the field \(F\) is purely transcendental over the function field of the product of law schemes. A vanishing relation at the generic point would hold on that smooth product by generic injectivity. Over \(\ol K(x,y)\) specialize one law to the symbol algebra \((x,y)_{n_i}\) using a primitive \(n_i\)-th root of unity, and all the others to split algebras. The residue at \(y=0\) is the class of \(x\) up to sign, of order \(n_i\). This proves independence after passage to \(\ol K\), hence also modulo constants over \(K\).

\hd{Generation}
Let \(F_1/F\) be the function field of the product of the torsors of matrix trivializations of the variable \(A_i\). As in Lemma~\ref{smooth}, \(F_1=K(\mathbf u)\) is purely transcendental over \(K\). Let \(K'/K\) be the function field of the product of the Severi--Brauer varieties of all the constant algebras used in the construction, taken over \(K\). After extension to \(K'(\mathbf u)\) every algebra in a polynomial equation splits. The product of the orbit opens is then rational by the cyclic-basis parametrization.

Consequently the image of \(\eta\) in \(\Br(K'(\mathbf u))\) is constant over \(K'\). Indeed, after adjoining the rational coordinates of those orbits the class comes from \(X_K\), so is unramified over \(K'\) by properness. The unramified Brauer group of a rational field over \(K'\) is \(\Br(K')\), and purely transcendental extension is injective on Brauer groups. This constant is the image of some \(b\in\Br(K)\). To see this, extend \(\eta_{F_1}\) to a nonempty open of the affine \(\mathbf u\)-space over \(K\). Over \(K'\) the equality with a constant holds on that open by generic injectivity. Evaluate at a \(K\)-point of the open, which exists since \(K\) is infinite.

Over \(F\) denote the products of the constant and variable Severi--Brauer varieties by \(P_c\) and \(P_v\), respectively, and the product of the variable trivialization torsors by \(T\). Put
\[
 M=F(P_c\times P_v),\qquad N=F(P_c\times P_v\times T).
\]
The product defining \(P_c\) is obtained by base change from \(K\). By geometric integrality and \(F(T)=K(\mathbf u)\),
\[
 F(P_c\times T)=\operatorname{Frac}\bigl(F(T)\otimes_K K'\bigr)=K'(\mathbf u).
\]
This field embeds in \(N\), so the class \(\eta-b\) vanishes over \(N\). But \(N/M\) is purely transcendental. Each variable algebra is split over \(M\), making its trivialization torsor a copy of the rational group \(\PGL_{n_i}\). Hence \(\eta-b\) already vanishes over \(M\). Amitsur's kernel theorem \cite{GS,CTS}, applied successively to the factors, shows that \(\eta-b\) is generated by the variable and constant classes. The latter come from \(K\). This proves generation modulo constants over \(K\), and the argument applies also to \(\ol K\).
\end{proof}

Lemmas~\ref{smooth} and~\ref{orbit} and Propositions~\ref{lift} and~\ref{full} complete the proof of Theorem~\ref{sumsets}.

\section{Classifying the spectra}\label{classification}

\subsection{Lengths of zero sums}

\begin{lemma}\label{coding}
Every nonempty additive subset \(D\) of \(\N\) is \(Z(G,S)\) for a finite abelian group and a nonempty subset. One can take \(G\) cyclic.
\end{lemma}
\begin{proof}
Let \(m=\min D\). The least elements in the occupied residue classes modulo \(m\), including \(m\) for the zero class, generate \(D\) under addition. Indeed all larger numbers in any one of these classes differ from its least element by a multiple of \(m\). The occupied residues form a subgroup, since they are closed under addition in a finite group. Consequently \(D\subseteq g\N\), with equality in all sufficiently large degrees, where \(g=\gcd D\).

Write \(a_1,\ldots,a_r\) for a finite generating list. In \(G=\bigoplus_i\Z/a_i\Z\) take the set \(S\) of coordinate generators. A sum is zero exactly when the multiplicity of the \(i\)-th generator is divisible by \(a_i\) for every \(i\). This proves the first assertion.

Here is a cyclic alternative. For \(D=\N\) use the trivial group. Otherwise all \(a_i\ge2\). Fix \(B\ge2\) such that every multiple of \(g\) at least \(B\) belongs to \(D\). Choose an integer \(R>B\). For each \(i\) take \(a_i-1\) different powers of \(R\), using disjoint sets of nonnegative exponents for the different indices, and append the negative of their sum to this block. Let \(U\) be the union of the blocks. Choose a prime \(q\) larger than \(g\) and \(B\sum_{u\in U}|u|\). Put
\[
               G=\Z/g\Z\oplus\Z/q\Z,\qquad
               S=\{(1,u):u\in U\}.
\]
The group is cyclic because \(q>g\) is prime. Each block sums to zero in \(G\), so every member of \(D\) occurs. Any zero sum has length divisible by \(g\). For a length less than \(B\) its second-coordinate sum vanishes already in \(\Z\). In the expansion in powers of \(R\), each coefficient is the difference between the multiplicity of a power and that of the negative term of its block. Its absolute value is less than \(R\). Successive reduction modulo \(R\) shows every coefficient is zero. Thus the length is a sum of the \(a_i\). At larger lengths divisibility by \(g\) suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Proposition~\ref{additive} gives (ii) implies (i). For (i) implies (iii), apply Lemma~\ref{coding} and Theorem~\ref{sumsets}. A finite extension of degree \(d\) gives a point precisely when \(0\in dS\), since a nonempty adelic closure requires a rational point. The remaining assertions follow from the same theorem. Finally a smooth projective geometrically unirational variety in characteristic zero is geometrically rationally connected, so (iii) implies (ii).
\end{proof}

\subsection{Arbitrary finite-type schemes}

\begin{proof}[Proof of Theorem~\ref{all}]
A point over a number field persists over extensions of every positive relative degree, which exist by Eisenstein's criterion. This gives closure under multiples. Partition the reduction of \(Y\) into finitely many smooth integral locally closed affine pieces by Noetherian induction. For a nonempty piece \(U\), let \(i(U)\) be the gcd of its closed-point degrees. Every element of \(D(U)\) is a multiple of \(i(U)\), by taking the image of a point. A zero-dimensional piece gives precisely those multiples. In positive dimension every sufficiently large multiple of \(i(U)\) occurs as the degree of a closed point by \cite[Proposition~7.5]{GLL}. The hypotheses hold since \(U\) is regular and generically smooth and \(k\) is Hilbertian. Taking the finite union gives eventual periodicity.

Conversely suppose \(D\) has eventual period \(t\), starting at \(b\). The eventual residues modulo \(t\) are closed under taking positive multiples. For any occupied residue \(a\), its multiples run through the subgroup generated by \(a\). Hence on \([b,\infty)\) membership in \(D\) is membership in a finite union \(\bigcup_j n_j\N\), with \(n_j\mid t\). It follows that
\begin{equation}\label{cover}
 D=\bigcup_{\substack{a\in D\\a<b}} a\N
       \ \cup\ \bigcup_j\{d\ge b:n_j\mid d\}.
\end{equation}
The first union contributes no extraneous degrees by closure under multiples. Each set displayed on the right is additive. Apply Theorem~\ref{main} to each and take the disjoint union. The smooth affine opens of Theorem~\ref{sumsets} give exactly the same point answers by \eqref{closure}.
\end{proof}

\begin{corollary}\label{pieces}
For nonempty \(D\) as in Theorem~\ref{all}, the minimum number of components in a uniform smooth projective realization whose components are geometrically rationally connected and satisfy \eqref{hp} separately is the least number of additive subsets of \(\N\) with union \(D\).
\end{corollary}
\begin{proof}
The ordinary spectrum of each component is additive by Proposition~\ref{additive}. Their union is \(D\), even when individual components do not realize their own spectra uniformly. Conversely use Theorem~\ref{main} on a minimum cover, which is finite by \eqref{cover}.
\end{proof}

By Corollary~\ref{pieces}, \(2\N\cup3\N\) requires two components in this class, since it omits \(2+3\). A smooth projective geometrically rationally connected variety with this ordinary spectrum would therefore have to violate \eqref{hp}. No unconditional exclusion of such a variety is used here.

\begin{corollary}
For \(k=\Q\), the sets in Theorem~\ref{all} are exactly those \(D\) for which a single simple rank-three matroid is representable over a number field \(L\) if and only if \([L:\Q]\in D\).
\end{corollary}
\begin{proof}
Representability is a finite-type condition, expressed by vanishing and nonvanishing of minors. For the converse take the affine presentation over \(\Q\) and spread its equations out over \(\Z\), clearing denominators. Cartwright's form of Mn\"ev universality \cite[Theorem~5.3]{Cartwright} gives a rank-three matroid with realization space an open of the product of this affine scheme with an affine space, projecting surjectively onto the scheme. A nonempty open of affine space over a number field has a rational point. Thus the transfer works over each such field. Deleting loops and retaining one element per parallel class leaves representability and rank unchanged.
\end{proof}

\section{The minimum order of the Brauer group modulo constants}\label{size}

For a nonempty additive set \(D\), let \(\mu(D)\) be the minimum order of a finite abelian group \(G\) admitting \(S\ne\varnothing\) with \(D=Z(G,S)\). Lemma~\ref{coding} gives a finite upper bound. Proposition~\ref{split} and Theorem~\ref{sumsets} show that
\begin{equation}\label{minimum}
  \mu(D)=\min_X|\Br(X)/\Br_0(X)| ,
\end{equation}
where \(X\) ranges over smooth projective geometrically rationally connected varieties satisfying \eqref{hp} and realizing \(D\) uniformly in the degree. One can attain the minimum with \(X\) geometrically unirational and \(\Br(X)/\Br_0(X)\simeq\Br(X_{\ol k})\) by restriction.

\begin{proof}[Proof of Theorem~\ref{optimal}]
For \(b=1\) use \(\PP^1\). Suppose \(b\ge2\) and \(D=\{d:d\ge b\}\). If \(D=Z(G,S)\), then \(0\notin S\), and \(S\) has at least two members since a singleton would give just the multiples of one order. Put \(A=S\cup\{0\}\), and \(0A=\{0\}\). For \(1\le j<b\) the only representation of \(0\) in \((j-1)A+A\) is \(0+0\), as any other would yield a positive zero sum in \(S\) of length less than \(b\). The unique-representation inequality of Scherk and Kemperman \cite{Kemperman,Nathanson} gives
\[
            |jA|\ge |(j-1)A|+|A|-1 .
\]
Iteration yields \(|G|\ge1+(b-1)|S|\ge2b-1\). The first inequality also follows from Hamidoune's Cayley graph bound \cite{Hamidoune} with cutoff \(b-1\), as in \cite[Theorems~6--7]{Nathanson}.

For equality take \(G=\Z/(2b-1)\Z\) and \(S=\{1,2\}\). The set \(dS\) consists of the residues of all integers from \(d\) to \(2d\). For \(d<b\) it misses zero. For \(b\le d\le2b-1\) the interval contains \(2b-1\), and for larger \(d\) it contains a full residue system. Apply \eqref{minimum}.
\end{proof}

\begin{example}
For \(b=4\), take \(\Z/7\Z\) with \(S=\{1,2\}\). The first four images, in numerator coordinates, are
\[
\begin{array}{c|cccc}
 h&1&2&3&4\\ \hline
 hS&\{1,2\}&\{2,3,4\}&\{3,4,5,6\}&\{4,5,6,0,1\}.
\end{array}
\]
A quartic extension with local degrees \(1,3\) allows \(1+6=0\) modulo seven. With degrees \(2,2\) one can use \(3+4\), and at a single quartic place zero itself occurs. Each case gives an actual global point by \eqref{closure}. For a cubic extension the possible sums are \(3S\), which misses zero.
\end{example}

\hd{Why uniformity matters}
For \(b=2\) the uniform minimum is three. The ordinary spectrum \(\{d\ge2\}\) already occurs with a group of order two. Indeed, take a smooth projective compactification \(Y\) of the homogeneous space of \(\mathrm{SL}_N\) over \(\Q\) in \cite[Example~4.13, \(p=2\)]{LWang}. It is geometrically unirational. The example gives points everywhere locally, a Brauer--Manin obstruction over \(\Q\) and an unramified Brauer group of order two modulo constants. The obstruction persists on \(Y\) by local density. The geometric stabilizer is a finite \(2\)-group with trivial outer Galois action, since the construction in \cite[Lemma~4.3 and Section~4.2]{LWang} uses a central class for a constant group. A central series with factors of order two thus works over every finite extension. By Harpaz and Wittenberg \cite[Th\'eor\`eme~B]{HW}, \(Y\) satisfies \eqref{hp}. As the example gives both a quadratic and a cubic point, Proposition~\ref{additive} gives all degrees at least two. In particular \(Y\) cannot realize this spectrum uniformly.

\hd{Multiples of a single integer} For \(n\N\), one has \(\mu(n\N)=n\). Indeed the order of any \(s\in S\) is an allowed length, and a singleton generator realizes equality. In the resulting model the local evaluation is constant at every place of every finite extension. Thus whenever \(n\mid[L:k]\) the entire adelic space is the closure of the rational points. For general \(S\), \eqref{closure} can restrict approximation even in an allowed degree.

\section{Degrees of zero-cycles}\label{cycles}

A zero-cycle is an integral linear combination of closed points, effective if all coefficients are nonnegative. The index is the gcd of the degrees of closed points.

\begin{corollary}\label{index}
For \(X,G,S\) as in Theorem~\ref{sumsets} put \(H=\langle S-S\rangle\) and let \(g\) be the order of \(s+H\) in \(G/H\) for any \(s\in S\). Let \(L/k\) be finite of degree \(d\).
\begin{enumerate}
\item For \(\delta>0\), an effective zero-cycle of degree \(\delta\) exists on \(X_L\) if and only if \(0\in(d\delta)S\).
\item For \(\delta\in\Z\), a zero-cycle of degree \(\delta\) exists on \(X_L\) if and only if \(g\mid d\delta\). Thus
\[
                      \operatorname{ind}(X_L)=g/\gcd(g,d).
\]
\end{enumerate}
In each case existence is equivalent to having local zero-cycles of the indicated kind and degree at all places of \(L\), orthogonal as a family to \(\Br(X_L)\).
\end{corollary}
\begin{proof}
All choices of \(s\) give the same coset. At \(w\mid p\) write \(h=[L_w:k_p]\). Evaluate the \(\beta_i\) on a closed point of degree \(m\) by corestriction from its residue field, followed by the local invariant. The invariant of a corestriction equals the invariant upstairs \cite{Serre}. Formula \eqref{local} therefore puts the vector in \((mh)S\), with the degree already accounted for.

The image of effective local cycles of degree \(\delta>0\) is exactly \((\delta h)S\). Inclusion follows by adding the contributions of closed points, and the opposite inclusion follows by summing \(\delta\) local rational points. For arbitrary coefficients the image is precisely
\[
                          \delta h s+H.
\]
Indeed each closed point contributes \(mhs\) modulo \(H\). Conversely, take differences of effective cycles of degrees \(N+\delta\) and \(N\) with both sufficiently large. By \eqref{stable} their images are full cosets of \(H\), giving every element of the displayed coset. When \(G=0\) the same formulas hold trivially.

At all other places the image is zero and local points exist. Summing over \(w\mid p\) gives \((d\delta)S\) in (i) and \(d\delta s+H\) in (ii). Constants contribute zero by reciprocity since the local degrees are all \(\delta\). Proposition~\ref{full} now gives the two tests for orthogonality. Every global cycle yields such a family by reciprocity over its constituent residue fields.

For sufficiency in (i), take an extension \(L'/L\) of degree \(\delta\). By \eqref{closure} there is a point over \(L'\). Pushing it down gives the required effective cycle, with multiplicity if the point is defined over a smaller field. For (ii), choose \(N\) a sufficiently large multiple of \(g\). If \(g\mid d\delta\), both \(dN\) and \(d(N+\delta)\) are large multiples of \(g\). By \eqref{stable} and (i) we can subtract two global effective cycles of degrees \(N+\delta\) and \(N\).
\end{proof}

For \(S=\{1,2\}\) modulo seven, the index over \(k\) is one, witnessed by the difference of effective cycles of degrees five and four. The least positive effective degree is four. In contrast, for \(S=\{1\}\) modulo \(n>1\), the index is \(n\) although local points exist everywhere and \(\Br_1(X)=\Br_0(X)\). Here the obstruction to a zero-cycle of degree one is transcendental.

\Needspace{14\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.
\end{document}